\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,top=23mm,bottom=24mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,lmodern,microtype,xcolor,fancyhdr}
\usepackage[bookmarksnumbered,colorlinks,linkcolor=teal,citecolor=teal,urlcolor=teal,pdftitle={Quadratic forms in 6 prime variables},pdfauthor={Nempnett Thrubwell}]{hyperref}
\definecolor{ink}{RGB}{31,69,84}
\newtheorem{thm}{Theorem}
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}

\newcommand{\E}{\mathbb E}
\newcommand{\T}{\mathbb T}
\newcommand{\cS}{\mathfrak S}
\newcommand{\cI}{\mathfrak I}
\newcommand{\vp}{\vartheta}
\newcommand{\op}{\mathrm{op}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Sp}{\operatorname{Sp}}

\newcommand{\ind}{\mathbf{1}}

\newcommand{\calM}{\mathcal M}

\newcommand{\calE}{\mathcal E}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\begin{document}
\thispagestyle{plain}

\begin{center}
{\LARGE\bfseries Quadratic forms in 6 prime variables\par}
\bigskip
{\large Nempnett Thrubwell\par}
\end{center}

\begin{abstract}
We obtain an asymptotic formula for the number of solutions of
$Q(p_1,\ldots,p_6)=N$ in primes $p_i\le X$, for integral quadratic forms
$Q$ in a nonempty Zariski open set. This reduces the number of variables
from seven in the work of Pei \cite{pei} to six.
\end{abstract}

\section{Statement and reduction}
Write $Q(z)=z^tMz$ with rational symmetric $M$ and $Q(\Z^6)\subset\Z$.
Put $[X]=\{1,\ldots,X\}$, $L=\log X$, $e(t)=\exp(2\pi i t)$,
$e_q(t)=e(t/q)$ and $\vp(n)=(\log n)\ind_{n\ {\rm prime}}$. We take $X$
integral and write $\T=\R/\Z$, with its probability measure.
Define
\begin{align*}
 \cI_Q(s)&=\int_\R e(-us)\int_{[0,1]^6}e(uQ(v))\,dv\,du,\\
 b_\ell(N)&=(1-1/\ell)^{-6}\lim_{j\to\infty}\ell^{-5j}
 \#\{z\bmod\ell^j: Q(z)\equiv N\bmod\ell^j,\ \ell\nmid z_1\cdots z_6\},\\
 \cS_Q(N)&=\prod_{\ell\ {\rm prime}} b_\ell(N).
\end{align*}

\begin{thm}\label{main}
There is a nonempty Zariski open set of six-variable forms on which, for
each fixed integral $Q$ and $A>0$, uniformly in the integer $N$,
\begin{equation}\label{weighted}
 X^{-4}\sum_{\substack{z\in[X]^6\\ Q(z)=N}}\prod_{i=1}^6\vp(z_i)
 =\cS_Q(N)\cI_Q(N/X^2)+O_{Q,A}(L^{-A}).
\end{equation}
In particular, if $N/X^2$ belongs to a fixed compact subset of
$Q((0,1)^6)$ and $Q(z)=N$ has a solution in $(\Z_\ell^\times)^6$ for
each prime $\ell$, the number of ordered prime solutions in $[X]^6$ is
\[
 (1+o(1))\cS_Q(N)\cI_Q(N/X^2)\frac{X^4}{(\log X)^6}.
\]
\end{thm}

Green \cite{green} obtained an asymptotic formula for quadratic forms
in eight prime variables, and Pei \cite{pei} for forms in seven prime
variables. Green used the Weil representation of the symplectic group
$\Sp_8$, while Pei used the Gowers $U^3$ norm. Here we return to
$\Sp_8$. It acts on the translation and modulation parameters of four
coordinates of a quadratic level set over a finite field. The argument
does not require a $U^3$ estimate.

The open set is specified by the block and rank tests in Sections
\ref{global}, \ref{finite}, \ref{proj} and \ref{primes}, with the finite
certificate in Appendix~\ref{cert}. Impose the elementary block tests
in Sections \ref{global}, \ref{finite} and \ref{primes} in every
coordinate order. The projection test of Section~\ref{proj}, including
the Jacobian, is needed for just \emph{one} fixed order.

Use $\widehat f(\xi)=X^{-1}\sum_{n\in[X]} f(n)e(-\xi n)$. The key result is
the following replacement estimate, with a power of the logarithm as large
as desired.
\begin{thm}\label{replace}
Let $|g_i|\le C L$ on $[X]$. Suppose some input $g_\nu$ satisfies, for
every fixed $K,H>0$,
\begin{equation}\label{maj}
 \sup_{q\le L^K,\ a\in\Z,\ |\tau|\le L^K}
 |\widehat g_\nu(a/q+\tau/X)|\ll_{K,H} L^{-H}.
\end{equation}
On the open set above one has, for every fixed $A>0$,
\[
 X^2\left|\int_\T S(\alpha)\,d\alpha\right|\ll_A L^{-A},\qquad
 S(\alpha)=X^{-6}\sum_{z\in[X]^6}\prod_i g_i(z_i)e(\alpha(Q(z)-N)).
\]
Constants may depend on $Q$, $C$ and the constants in \eqref{maj}.
\end{thm}

The factor $X^2$ is critical. Cauchy's inequality and a count involving
two coordinates reach this scale up to logarithms. This allows us to
sample the \emph{signed} integral at fractions with denominator $pd\asymp X$,
where $p,d$ are primes with $d/p$ a large power of $L$. Averaging the
numerators gives a pair of finite quadratic level sets. The six inputs
become matrices from the smaller field to the larger one.

Here is the source of the saving. At large singular ranks we project
the larger field's tensor on four coordinates and the smaller field's
tensor on the other two. The rank factors cancel against the six
singular-value bounds. The resulting scale is $d^{1/2}p^{3/2}$, smaller
than the critical $pd$ by $\sqrt{p/d}$. The four-coordinate projection
estimate \eqref{four} is the main finite-field input. The small ranks
are treated separately in Section~\ref{ranks}.

\section{From the circle to two finite fields}\label{global}
For the initial bounds only, relabel the input satisfying \eqref{maj}
as $g_1$. The elementary block hypotheses are available in this order.
Write $z=(x,y)$ with $x$ of dimension two, and put
\[
 Q(x,y)=Q_x(x)+x^tBy+\tfrac12 y^tCy,\qquad
 I=\{1,2\},\quad J=\{3,4\}
\]
where $I,J$ index $y$. Require $B_I,B_J$ and the stacked matrices
$\left(\begin{smallmatrix}B\\ C_{I,*}\end{smallmatrix}\right),\left(\begin{smallmatrix}B\\ C_{J,*}\end{smallmatrix}\right)$ invertible. These are nonempty
open tests, as seen with $B=[I_2\ I_2]$, $C=2I_4$. Put $f_i=g_{i+2}$,
extended by zero. Define
\[
 A_i(h,\xi)=X^{-1}\sum_n f_i(n+h)\overline{f_i(n)}e(n\xi).
\]
For each $h$ the sum over the $X$ frequency intervals of length $1/X$ of
the squared suprema of $A_i$ is $O(L^4)$. Indeed use the rescaled
one-dimensional Sobolev inequality on each interval and Parseval for
$A_i$ and $X^{-1}\partial_\xi A_i$. Fixed enlargements of the intervals
are harmless.

\subsection{The initial bounds}
Choose a Dirichlet approximation $\alpha=a/q+\beta/X^2$ with $(a,q)=1$,
$q\le X$, $|\beta|\le X/q$. Use a measurable choice. Write $R=X/q$,
$V=1+|\beta|$. We also use $R,V$ for dyadic scales. A block has measure
$O(V/R^2)$. Uniformly for any fixed $c$ and any $\xi$,
\begin{equation}\label{occup}
 \#\{n: |n|\le cX,\ \|\alpha n-\xi\|_{\T}\le c/X\}\ll_c R/V.
\end{equation}
Only $O_c(1)$ residues modulo $q$ occur. In each, the drift has step
$|\beta|q/X^2$ over $O_c(R)$ integers, giving the claim also when
$|\beta|\le1$.

Cauchy in $x$ gives
\begin{equation}\label{weyl}
 |S(\alpha)|^2\ll L^4 X^{-4}
 \sum_{\substack{|h|_\infty\le X\\\|\alpha Bh\|_{\T^2,\infty}\le c/X}}
 \prod_{i=1}^4 |A_i(h_i,\alpha(Ch)_i)|.
\end{equation}
For this, majorise the $x$ box in the squared inner sum by a nonnegative
function $\rho(x/X)$ with compactly supported Fourier transform, for
instance a sufficiently dilated product of even powers of sinc. Extend
the $x$ sum to the lattice. On expanding, $Q_x$ cancels and Poisson
summation gives the constraint in \eqref{weyl}.

Integrate and apply Cauchy in $(\alpha,h)$ to the pairs $I,J$. In the
first squared factor fix $h_I$ and the cells for $\alpha(Ch)_I$. The
stacked matrix forces $\alpha h$ into $O_Q(1)$ boxes of side $O_Q(1/X)$
modulo one. Thus there are $O((R/V)^2)$ choices of $h_J$ at each $\alpha$.
For $m=\max_{i\in I}|h_i|>0$ and $g=\gcd(h_1,h_2)$ the measure of
$\alpha$ satisfying the first two box conditions is
\[
 \ll X^{-2}+\frac{g}{Xm}.
\]
Indeed use the entry of size $m$ to obtain intervals of length $O(1/(Xm))$.
The second entries at their centres form a grid of step $g/m$ repeated
$g$ times, leaving $O(g+m/X)$ intervals. Use measure one for $m=0$.
Summing over $h_I$ costs $O(L)$ since
$\sum_{|j|\le m}\gcd(j,m)\ll m\,\tau(m)$, with $\tau$ the divisor function.
Sum the squared suprema over the cells. The other pair gives the same
bound, whence
\begin{equation}\label{bulk}
 \int_{R,V}|S|^2\ll X^{-4}L^{13}(R/V)^2,\qquad
 \int_{R,V}|S|\ll X^{-2}L^{13/2}V^{-1/2}.
\end{equation}

We give details on the narrow arcs to keep track of the order in which
the parameters can be chosen. Uniformly after any linear modulations of
the four $f_i$, put
\[
 V_{a,q}=\E_{x\bmod q}
  \left|X^{-4}\sum_y\prod_i f_i(y_i)e_q(aQ(x,y))\right|^2.
\]
Then, for $q\asymp Q_0$, $q\le X$,
\begin{equation}\label{farey}
 \sum_{q\asymp Q_0}\ \sum_{a\bmod q}^{*} V_{a,q}
 \ll L^9/Q_0^2 .
\end{equation}
Orthogonality in $x$ imposes $Bh=0\bmod q$. Repeat the pair argument
with $O((X/Q_0)^2)$ choices of $h_J$. For $m>0$ the preceding
$O(g+m/X)$ intervals contain $O(1+gX/m)$ fractions by spacing
$\gg X^{-2}$. For $m=0$ use $O(Q_0^2)$. The sum of these bounds in
$h_I$ is $O(X^2 L)$. Multiplying by $X^{-4}(X/Q_0)^2 L^8$ gives
\eqref{farey}. The star denotes reduced numerators.

For the stationary variables set
$G_{i,q}(r)=(q/X)\sum_{n\equiv r(q)}g_i(n)e(\tau_i n/X)$.
Use probability norms on residues here. We have $\|G_{2,q}\|_2\ll L$ and,
for any fixed $K,H$ and $|\tau_1|\le L^K$,
\begin{equation}\label{large}
 Q_0^{-1}\sum_{q\asymp Q_0}\|G_{1,q}\|_2^2
 \ll L^{-H}+L^2 Q_0/X.
\end{equation}
By Parseval, grouping fractions by reduced denominator bounds the left
side up to an absolute factor by
\[
 \sum_{r\le 2Q_0}r^{-1}\sum_{a\bmod r}^*
 |\widehat g_1(a/r-\tau_1/X)|^2 .
\]
Use \eqref{maj} through $L^{H+4}$ with a sufficiently large exponent.
For $r\asymp D$ above this threshold, the reduced fractions are spaced
by $\gg D^{-2}$. To see the large sieve bound needed here, put
$F(\xi)=\widehat g_1(\xi-\tau_1/X)$ and take disjoint intervals of
length $\delta\asymp D^{-2}$ about these fractions. At the centre of
each interval, $|F|^2$ is bounded by its average there plus the integral
of $2|F F'|$ there. Summing and using Parseval gives
\[
 \sum_{r\asymp D}\sum_{a\bmod r}^*|F(a/r)|^2
 \ll \delta^{-1}\|F\|_2^2+\|F\|_2\|F'\|_2
 \ll (D^2+X)L^2/X .
\]
The contribution of this block to the preceding weighted sum is
$O(L^2(D^{-1}+D/X))$. Summing the geometric series proves \eqref{large}.

Cauchy in $x\bmod q$, then in $q,a$, bounds the sum of the absolute
linearly twisted values of $S(a/q)$ on a denominator block by
\[
 \ll L^{11/2}(L^{-H/2}+L\sqrt{Q_0/X}).
\]
Here \eqref{farey} supplies the first factor and \eqref{large} the second.
Without any restriction on $\tau_1$ one may use $O(L)$ in the parentheses.
For $|\beta|\le U$, separate $e(\beta Q(z/X))$ into linear modulations
after a smooth cutoff equal to one on the box. Its Fourier $L^1$ norm
is $O(U^4)$ for $U\ge1$, by four derivatives and Cauchy in six dimensions.
When $U$ is a fixed power of $L$, the tail beyond $|\tau|_\infty>L^K$
is smaller than any prescribed inverse power of $L$ by taking $K$ large.
Apply the uniform bound to the tail.

For definiteness take $A\ge1$ and set
\[
 u=2A+30,\quad t=2A+12u+50,\quad b=2A+2t+30,\qquad
 U=L^u,\quad T=L^t,\quad \Delta=L^b .
\]
By \eqref{bulk} the contribution of $V>U$ to $\int|S|$ is
$O(X^{-2}L^8 U^{-1/2})$. For $V\le U$, $R>T$, the preceding narrow-arc
bound integrated in $\beta$ and summed over denominator blocks gives
$O(X^{-2}(L^{-A-5}+L^8 U^5 T^{-1/2}))$ by taking $H,K$ large.
Consequently
\begin{equation}\label{out}
 \int_{R>T}|S|\ll_A X^{-2}L^{-A-3},\qquad
 \|\ind_{R\le T}S\|_{L^2(\T)}\ll X^{-2}L^8 T .
\end{equation}

\subsection{Sampling the signed integral}
We now return to the original coordinate order in which the Jacobian
test holds. The function $S$ and estimates \eqref{out} are unchanged.
The remainder of the argument makes no use of the position $\nu$.

Put $r=\sqrt X$. For a fixed $\lambda>0$ to be chosen last, let
\begin{equation}\label{ranges}
 K_*=L^\lambda,\quad P=r/K_*,\quad D=128rK_*,
 \qquad p\in[P,2P],\quad d\in[D,2D],
\end{equation}
where $p,d$ are primes. Thus $128X\le pd\le512X$ and both primes lie
between $X^{0.4}$ and $X^{0.6}$ for large $X$. The exponents in logarithmic
losses below are independent of $\lambda$ unless explicitly stated.
For a nonnegative smooth compactly supported bump $\phi$ of integral one,
periodise the summands of
\[
 \calM(\alpha)=\sum_{p,d}\sum_{a\bmod d}^{*}\sum_{c\bmod p}^{*}
  \phi\left(\frac{X^2}{\Delta}\left(\alpha-\frac ad-\frac cp\right)\right),
 \qquad \mu=\int_\T\calM\asymp\Delta/L^2 .
\]
The mean follows by prime counting. The centres are distinct reduced
fractions spaced by $\gg X^{-2}$, so $\calM/\mu\ll L^2$. For $k\ne0$
the Fourier coefficient is
\[
 \frac{\Delta}{X^2}\widehat\phi(k\Delta/X^2)
 \sum_{p,d} c_p(k)c_d(k),\qquad c_p(k)=p\ind_{p\mid k}-1 .
\]
Now $\sum_p|c_p(k)|\ll P(1+\log(2|k|)/L)$ by counting prime divisors,
and similarly for $d$. Parseval and rapid decay give
$\int|\calM-\mu|^2\ll\Delta$. Thus by \eqref{out} insertion of
$\calM/\mu$ into the integral of $S$ costs
$O_A(X^{-2}L^{-A})$, since $L^{10}T/\sqrt{\Delta}\le L^{-A}$.

We may omit any subset $\calE$ of pairs of relative size $\eta$ at
additional cost $O_A(X^{-2}(L^{-A}+L^9T\sqrt{\eta}))$. Indeed its sub-sum
divided by $\mu$ has integral $O(\eta)$, supremum $O(L^2)$ and hence
$L^2$ norm $O(L\sqrt{\eta})$. Use \eqref{out} once more.

For a prime $q$ let $W_q$ be the real tensor on $\F_q^6$ given by
\begin{equation}\label{W}
 W_q(z)=\ind_{Q(z)=N\bmod q}-q^{-1}
       =q^{-1}\sum_{a\bmod q}^{*}e_q(a(Q(z)-N)).
\end{equation}
From now on finite vectors and matrices have counting norms. View
$g_i/\sqrt X$, extended by zero, as a $d$ by $p$ matrix $F_i$ via
$n\mapsto(n\bmod d,n\bmod p)$. Let $F_i^{(j)}$ denote the matrix with
entries multiplied by $e_{pd}(jn)$. This is multiplication by one
diagonal unitary on each side. Define
\begin{equation}\label{contract}
 {\cal C}_{p,d}(j)=
 \left\langle W_d,\left(\bigotimes_{i=1}^6 F_i^{(j_i)}\right)W_p\right\rangle ,
 \qquad j\in\Z^6 .
\end{equation}
The numerator averages at fixed $p,d$ insert $W_d W_p$ times
$(1-1/d)^{-1}(1-1/p)^{-1}$. For the remaining shift $\beta/X^2$,
expand $e(\beta Q(z/X))$ after a fixed smooth cutoff on the scaled
box, with period $pd/X$ in each scaled variable. As before the sum of
absolute coefficients is $O((1+|\beta|)^4)$, uniformly in the period.
All characters are now of the form $e_{pd}(j\cdot z)$. The original
normalisation $X^{-6}$ and the six factors $X^{-1/2}$ leave $X^{-3}$
outside \eqref{contract}. Since the weights of the prime pairs in the
mean are comparable, this proves
\begin{equation}\label{reduce}
 X^2\left|\int S\right|\ll_A
 L^{-A}+L^9 T\sqrt{\eta}
 +X^{-1}\Delta^4\,\E_{p,d}\ind_{(p,d)\notin\calE}
                       \max_j|{\cal C}_{p,d}(j)|.
\end{equation}
The expectation is uniform over all pairs. Taking absolute values
only after the numerator averages is essential here.

\section{Elementary estimates for the finite quadratic tensor}\label{finite}
Throughout the finite-field argument $q$ is a sufficiently large prime.
The estimates are uniform in $N\bmod q$. The Fourier transform on a
finite vector space is unitary, with negative sign in the exponent.
Projections always mean orthogonal projections. If they are applied on
some coordinates, the identity acts on the others.

\begin{lemma}\label{easy}
For generic $M$ the following hold.
\begin{enumerate}
\item $\|W_q\|_2\ll q^{5/2}$. Viewed as a matrix from any four coordinates
to the other two, $W_q$ has operator norm $O(q^{3/2})$. Thus projecting
any two coordinates to dimensions $R_1,R_2$ gives a tensor of norm
$O(q^{3/2}\sqrt{R_1R_2})$.
\item Fix $k\le5$ Fourier coordinates at prescribed frequencies.
The resulting tensor has norm $O(q^{(5-k)/2})$. For $k=2$ it has
operator norm $O(q)$ from any three of the remaining coordinates to the
fourth.
\item With $Q^*(\xi)=\xi^tM^{-1}\xi$, the full Fourier transform satisfies
\[
 |\widehat W_q(\xi)|\ll
 \begin{cases}
 q^{-1/2},&q\nmid N,\\
 \ind_{Q^*(\xi)=0}+q^{-1},&q\mid N .
 \end{cases}
\]
\end{enumerate}
\end{lemma}
\begin{proof}
For the first operator bound write the form as
$x^t A x+2x^t B y+y^t C y$, in dimensions two and four. Require $C$
and $E=BC^{-1}B^t$ invertible. Expand the Gram matrix of the rows using
\eqref{W} with numerators $u,v$. The terms $u=v$ contribute only on the
diagonal, there $O(q^3)$. For $u\ne v$ put $\delta=u-v$, $\theta=v/\delta$.
Completing the four $y$ squares cancels the factor $q^{-2}$ and leaves,
up to a constant of modulus one,
\[
 \sum_{\theta\ne0,-1}\ \sum_{\delta\ne0} e_q(\delta P_{x,x'}(\theta)),
 \qquad w=(1+\theta)x-\theta x',
\]
where
\[
 P_{x,x'}(\theta)=(1+\theta)(x^t A x-N)-\theta(x'^t A x'-N)
 -w^t E w.
\]
This is $O(q)$ unless $(x-x')^tE(x-x')=0$, since otherwise there are at
most two roots in $\theta$. The $O(q)$ remaining $x'$ cost $O(q^2)$
each. Absolute row sums are $O(q^3)$, proving the operator bound.
The projection estimate follows by the Hilbert--Schmidt norm inequality.
The full norm also follows by counting zeros of a nonconstant quadratic.

Completing all six squares gives, for a constant $|\epsilon_q|=1$,
\begin{equation}\label{FT}
 \widehat W_q(\xi)=\epsilon_q q^{-1}\sum_{u\ne0}
                 e_q(-uN-Q^*(\xi)/(4u)).
\end{equation}
Part 3 follows from the Weil bound for Kloosterman sums \cite{weil}
when both coefficients are nonzero, and orthogonality otherwise.
As a function of the single value $Q^*(\xi)$ the right hand side has
sum of squares at most one. If all diagonal entries of $M^{-1}$ are
nonzero, at most $2q^{5-k}$ completions give any prescribed value.
This proves the norm estimate in part 2.

For its remaining assertion, transforming the four unfixed coordinates
by separate Fourier transforms leaves the operator norm unchanged,
since these are unitaries on the two sides. We can therefore use \eqref{FT}, substituting
$v=-1/(4u)$, and complete the linear terms in the four unfixed variables
by a translation. The four-variable quadratic part is a principal block
of $M^{-1}$. Require it nonsingular and write it in dimensions one and
three as $Ax^2+2x B y+y^t C y$, with $C$ nonsingular and $B\ne0$.
The matrix is, up to a unit scalar,
\[
 q^{-1}\sum_{v\ne0}e_q\big(v(Ax^2+2x B y+y^t C y+c)+c'/v\big).
\]
In its row Gram matrix equal numerators contribute $O(q^2)$ on the
diagonal only. For unequal numerators use $\delta,\theta$ as above.
The three-dimensional Gauss sum gives a factor of modulus $q^{-1/2}$
after normalisation, with a quadratic character $\chi(\delta)$. For
each $\theta$ the remaining sum has the form
$\sum_{\delta\ne0}\chi(\delta)e_q(a\delta+b/\delta)$.
Its modulus is at most $2\sqrt q$. Indeed for $b=0$ this is a Gauss
sum, and for $b\ne0$ it equals
$\chi(b)G(\chi)\sum_{s^2=4ab} e_q(s)$, as is seen by Fourier transforming
in $a$ and using $G(\chi)^2=\chi(-1)q$, where
$G(\chi)=\sum_s\chi(s)e_q(s)$. Thus unequal numerators contribute $O(q)$
per entry. The absolute row sum is $O(q^2)$, as required.
\end{proof}

The block tests used here are nonempty open tests separately. For
conditions involving the inverse, inversion is a birational map on
nonsingular symmetric matrices. Each required principal block can be
chosen generically, as can the rectangular block $B$ above.

\section{Projections on four coordinates}\label{proj}
The following estimate permits the two prime factors to have different
sizes without a loss in the main range of ranks.

\begin{prop}\label{fourprop}
Fix the first four coordinates. For $M$ satisfying the tests in this
section and arbitrary projections $P_i$ of ranks $R_i$ on these
coordinates, one has
\begin{equation}\label{four}
 q^{-5}\| (P_1\otimes P_2\otimes P_3\otimes P_4\otimes I\otimes I) W_q\|_2^2
 \ll \prod_{i=1}^4 (R_i/q)+q^{-1/18}.
\end{equation}
No arithmetic structure is assumed of the ranges of
the projections.
\end{prop}

\subsection{Expansion in translations and modulations}
On $\ell^2(\F_q^m)$ write
\[
 D(h,k)f(z)=e_q(k^t(z-h/2)) f(z-h).
\]
These unitaries are an orthogonal basis for the space of operators in
the Hilbert--Schmidt inner product, with squared norms $q^m$. Write
$P_i=\sum_{h,k}c_i(h,k)D(h,k)$ in dimension one. Then
\[
 c_i(0,0)=R_i/q,\qquad \sum_{h,k}|c_i(h,k)|^2=R_i/q.
\]
In the following computation $h,k$ have four components and are
extended by zeros to six. The left side of \eqref{four} is the sum
against $\prod_i c_i(h_i,k_i)$ of
\begin{equation}\label{pauli}
 q^{-5}\sum_{z\in\F_q^6}
  W_q(z+h/2)W_q(z-h/2)e_q(k^t z).
\end{equation}
Take $r,s\ne0$ as the numerators for the second factor and the
conjugate of the first, respectively. The equal numerators give
$q^{-1}\sum_{r\ne0}\ind_{k=2rMh}$. At $h=0$ this contributes at most
$\prod_i(R_i/q)$. Otherwise $h$ lies in the two-plane
$V=\ker M_{\{5,6\},\{1,2,3,4\}}$.
Require, for each of the pairs $I=\{1,2\}$ and $J=\{3,4\}$, that
both $h\mapsto h_I$ and $h\mapsto(Mh)_I$ (respectively with $J$)
be invertible on $V$. These conditions hold for example with the
upper four-block $I_4$ and the bottom left block $[I_2\ I_2]$, choosing
the bottom right block to ensure nonsingularity. Then
$(h,r)\mapsto(h_I,2r(Mh)_I)$ is injective for $h\in V\setminus\{0\}$.
Cauchy between the pairs bounds the nonzero part by
$q^{-1}\prod_i\|c_i\|_2$.

For $r\ne s$ put $a=r-s$, $b=-(r+s)/2$. Completing the six squares in
\eqref{pauli} gives the rest as
\begin{equation}\label{off}
 \epsilon'_q q^{-4}\sum_{\substack{a\ne0,\ b\in\F_q\\ a^2\ne4b^2}}
 e_q(-aN)\,e_q\big(\Phi_{a,b}(h,k)\big),\qquad
 \Phi_{a,b}=\frac a4 Q(h)-\frac{Q^*(k+2bMh)}{4a},
\end{equation}
where $|\epsilon'_q|=1$. The six-dimensional Gauss factor is independent
of $a$. Order $x=(h_I,k_I)$ and $y=(h_J,k_J)$ as row and column indices.
Write $U_{a,b}(x,y)=q^{-2}e_q(\Phi_{a,b}(x,y))$. It remains to prove
\begin{equation}\label{mix}
 \left\|\E_{a,b}\gamma_{a,b}U_{a,b}\right\|_{\op}\ll q^{-1/18}
 \qquad (|\gamma_{a,b}|\le1),
\end{equation}
where the average is over the admissible pairs in \eqref{off}. Indeed
the factor $q^{-4}$ in \eqref{off} pays for $q^{-2}$ in each kernel
and the average over the two parameters. The two input norms multiply
to $\prod_i\|c_i\|_2\le1$.

\subsection{A symplectic averaging argument}
Write the Hessian of $\Phi_{a,b}$ in the indicated order as
$\left(\begin{smallmatrix}L_0&H\\H^t&R_0\end{smallmatrix}\right)$.
The matrix $H$ is invertible for the admissible parameters provided
$M_{I,J}$ and $(M^{-1})_{I,J}$ are invertible. Thus $U_{a,b}$ is
unitary by orthogonality. The associated symplectic map $G(a,b)$ is
\begin{equation}\label{symmap}
 X_0=-H^{-t}[R_0\ I_4],\qquad
 G=\begin{pmatrix}X_0\\ L_0X_0+[H\ 0]\end{pmatrix}.
\end{equation}
Indeed it sends $(y,-\partial_y\Phi)$ to $(x,\partial_x\Phi)$.
Direct substitution in the kernel gives the exact identity
\[
 U_{a,b}D(\xi)U_{a,b}^*=D(G(a,b)\xi),\qquad \xi\in\F_q^8.
\]
For example, for input displacement $(v,w)$ the output displacement
is $(v',w')$ with $H^t v'=-R_0v-w$ and $w'=L_0v'+Hv$.
The halves in $D$ match the constant phases. These formulas also give
$G^t J_0 G=J_0$ for
$J_0=\left(\begin{smallmatrix}0&I_4\\-I_4&0\end{smallmatrix}\right)$.

Consider the rational map of 36 parameters
\begin{equation}\label{word}
 {\cal G}=\prod_{j=0}^{17}G(a_j,b_j)^{(-1)^j}
 \quad\text{in increasing order, with values in }\Sp_8 .
\end{equation}
We impose the open condition that its differential has rank 36 at
$a_j=1,b_j=j$. Appendix~\ref{cert} gives an exact witness. The condition
is preserved modulo all sufficiently large primes for each fixed form
in the open set.

For independent uniform admissible parameters, the distribution of
\eqref{word} is a sum of a measure of mass $O(q^{-1})$ and a measure
bounded by a constant times uniform measure on $\Sp_8(\F_q)$. To see
this, the exceptional set where the differential has rank less than 36
has size $O(q^{35})$ by the polynomial zero bound. At each regular
point there is a choice of 36 matrix entries with nonsingular Jacobian.
For a fixed output, the equations specifying those entries have bounded
degree after clearing denominators. They have $O(1)$ simple solutions,
by the isolated-point bound of B\'ezout. There are only a bounded
number of choices of entries. Equivalently, for 36 polynomial equations
$f_i=0$ of degrees at most $D_0$, perturb them to
$f_i+t x_i^{D_0+1}=0$. Each simple solution lifts recursively over
$\F_q[[t]]$ by its invertible Jacobian. Over $\F_q((t))$ the quotient
has dimension at most $(D_0+1)^{36}$ by reducing powers, so there are
at most that many distinct lifts. Finally
$|\Sp_8(\F_q)|=q^{16}\prod_{i=1}^4(q^{2i}-1)\asymp q^{36}$.

Here is the needed bound for the uniform measure. For a unit vector
$f$ on $\F_q^4$ set $A_f(\xi)=\langle f,D(\xi)f\rangle$. For any
unitary $U_g$ implementing $g$ on the $D(\xi)$, orthogonality gives
\begin{equation}\label{haar}
 |\langle f,U_g f\rangle|^2
   = q^{-4}\sum_{\xi} A_f(\xi)\overline{A_f(g\xi)}.
\end{equation}
This follows by expanding the rank-one projector onto $f$. The right
side is nonnegative for every symplectic $g$. Indeed the linear map
$D(\xi)\mapsto D(g\xi)$ preserves multiplication and adjoints by the
Weyl multiplication law, and preserves the trace. It sends the rank-one
projector to a rank-one projector. The group is transitive on nonzero
vectors by extension to symplectic bases. Also $\sum_\xi D(\xi)$ is
$q^4$ times reflection $f(z)\mapsto f(-z)$, by summing over modulations.
Thus the uniform mean of \eqref{haar} equals
\[
 q^{-4}\left(1+\frac{|\sum_{\xi\ne0} A_f(\xi)|^2}{q^8-1}\right)\le 3q^{-4}.
\]

Put $U=\E_{a,b}\gamma_{a,b}U_{a,b}$. Expand
$\langle f,(UU^*)^9 f\rangle$. Each product of unitaries implements
the corresponding word \eqref{word}, and all scalar weights have modulus
at most one. Taking absolute values, using the distribution bound on the
word and then Cauchy and \eqref{haar}, gives $O(q^{-1}+q^{-2})$.
Taking the supremum over unit $f$ proves \eqref{mix}, and hence
Proposition~\ref{fourprop}.

\section{The contraction estimate}\label{ranks}
We return to \eqref{ranges} and \eqref{contract}, with $r=\sqrt X$.
This section proves the estimate
\begin{prop}\label{CRT}
For $|N|\ll_Q X^2$ and any fixed $J>0$, outside a set of pairs of relative size $O(L^{-J})$,
\begin{equation}\label{goal}
 \max_{j\in\Z^6}|{\cal C}_{p,d}(j)|\ll L^{C_J}\, X/K_*,
\end{equation}
where $C_J$ is independent of $\lambda$. The threshold for $X$ may
depend on $\lambda$. The only condition on the six inputs here is $|g_i|\ll L$.
\end{prop}
The restriction on $N$ is harmless in Theorem~\ref{replace}, since
outside a sufficiently large multiple of this range its integral is
zero. When $N\ne0$ include in the exceptional set all pairs for which
$p$ or $d$ divides $N$. Only $O_Q(1)$ primes in our ranges divide
such an $N$, so their pairs have relative size $O_Q(L/P)$.

\subsection{A decomposition valid for every pair}
Set $m=16X$. For one input write $f=g_i/\sqrt X$ on $\Z/m\Z$ by
zero extension and take its unitary Fourier coefficients $c_j$.
We have $\sum|c_j|^2\ll L^2$. Take as one piece all coefficients
$|c_j|\le r^{-1/2}$, called the residual piece. Divide the rest into
$O(L)$ pieces by dyadic absolute size, grouping all those above one
together. We call these sparse pieces. For each sparse piece choose a
scale $1\le s\le r$ so its support has size $O(L^2s)$ and
$|c_j|\ll Ls^{-1/2}$. This is possible by using the inverse square of
the dyadic size, clipped to $[1,r]$. Set $s=r$ for the residual piece.

After inverse transform multiply each piece by $\psi(n/m)$ using centred
representatives, where $\psi$ is smooth, supported in $(-1/4,1/4)$ and
identically one on $[0,1/16]$. Denote any resulting piece by $G(n)$,
also extended by zero on $\Z$. These pieces still sum to $f$. Uniformly
in all pieces we have
\begin{equation}\label{piece}
 \|G\|_2\ll L,\qquad
 \|G\|_\infty\ll L^{O(1)} r^{-1/2},\qquad
 \|\widehat G\|_{\ell^\infty(\Z/m\Z)}\ll L^{O(1)}s^{-1/2}.
\end{equation}
For the last estimate the cutoff has bounded Fourier algebra norm.
For the middle estimate each sparse inverse transform is at most
$O(L^{O(1)}\sqrt{s/m})$, and the residual is the original vector minus
the sparse pieces. All these statements refer to counting norms.

For each sparse piece we shall also need its unitary Fourier expansion
on $\Z/(pd)\Z$. Each frequency $j$ on the original grid contributes
at frequency $k$ with multiplier
\[
 (mpd)^{-1/2}\sum_{n\in\Z}\psi(n/m)e\big(n(j/m-k/(pd))\big).
\]
Put $k_j$ equal to the nearest integer to $pd\,j/m$, taken modulo $pd$.
At $k=k_j+l$, $|l|\le pd/2$, the multiplier is $O_H((1+|l|)^{-H})$
by summation by parts, since $pd/m$ lies between fixed constants.
The map $j\mapsto k_j$ is injective. Thus the sum of absolute
coefficients is $\ll L^{O(1)}\sqrt s$. For each fixed offset $l$ the
frequencies are distinct and the coefficients are
$\ll L^{O(1)}s^{-1/2}(1+|l|)^{-3}$. Under the Chinese remainder
identification each normalised character is a tensor product of two
normalised characters and the pair of frequencies determines the
original frequency uniquely.

\subsection{A mean fourth moment}
Let $F_G$ be the $d$ by $p$ matrix associated to $G$. We claim
\begin{equation}\label{purity}
 \E_{p,d}\tr((F_G F_G^*)^2)\ll L^{O(1)}(1/P+1/s).
\end{equation}
Write $w_D(h)=\E_d\ind_{d\mid h}$, $w_P(k)=\E_p\ind_{p\mid k}$.
The trace counts rectangles in the two residue coordinates. Since
$G$ is supported in $(-m/4,m/4)$ and $pd\ge128X$, their congruence
of opposite sums is an equality in $\Z$. Hence the left side equals
\[
 \sum_{n,h,k\in\Z}
 G(n)\overline{G(n+h)}G(n+h+k)\overline{G(n+k)}\,w_D(h)w_P(k).
\]
On the nonzero differences in this sum $w_D(h)\ll L/D$ and
$w_P(k)\ll L/P$, by prime counting and the bounded number of prime
divisors in these ranges. The $h=0$ contribution is
$\ll\sum_n |G(n)|^4+(L/P)\|G\|_2^4\ll L^{O(1)}/P$.

For fixed $h$, the sum in $n,k$ with weight $w_P(k)$ is nonnegative.
Indeed it is an average of sums over residue classes of squared absolute
values of the sums of $G(n)\overline{G(n+h)}$ in those classes.
We can therefore majorise $w_D(h)$ for $h\ne0$ by $O(L/D)$ and
reinsert $h=0$. Now for fixed $k$ the sum in $n,h$ is
$|\sum_nG(n)\overline{G(n+k)}|^2$. Separate $k=0$ and majorise
$w_P(k)$ elsewhere. The resulting bound for the original $h\ne0$ part is
\[
 \ll \frac{L}{D}\|G\|_2^4+
 \frac{L^2}{DP}\sum_k\left|\sum_n G(n)\overline{G(n+k)}\right|^2
 =\frac{O(L)}{D}\|G\|_2^4+
 O\left(\frac{m L^2}{DP}\sum_{j\bmod m}|\widehat G(j)|^4\right).
\]
Here the support length less than $m/2$ prevents any overlap of distinct
integer differences modulo $m$. This proves \eqref{purity} by \eqref{piece}.

Markov's inequality and a union bound over the $O(L)$ pieces of all
inputs discard $O(L^{-J})$ of the pairs so that simultaneously
\begin{equation}\label{sv}
 \|F_G\|_{\HS}\ll L,\qquad
 \tr((F_G F_G^*)^2)\ll L^{C(J)}(1/P+1/s).
\end{equation}
These hold unchanged for all modulations in \eqref{contract}. The
modulations merely translate the Fourier frequencies of a sparse piece.
We fix a retained pair and a choice of one piece per slot.

\subsection{Ranks near the maximum}
For a matrix with singular values in decreasing order, group the
indices into blocks $R\le j<2R$ for powers of two $R\le p$, stopping
at $p$. A block of index $R$ has rank at most $R$ and by \eqref{sv}
its operator norm is
\begin{equation}\label{block}
 \ll L^{C(J)}
 \min\left(R^{-1/2},\ \big((1/P+1/s)/R\big)^{1/4}\right).
\end{equation}
In the first bound one may take $O(L R^{-1/2})$ directly from the
Hilbert--Schmidt norm. For a choice
of blocks, project $W_d$ and $W_p$ onto the corresponding left and
right singular spaces on any chosen coordinates. This leaves the
contraction unchanged. Cauchy bounds it by the product of the two
projected norms times the six operator norms. Spaces of dimension
less than $R$ may be enlarged to dimension $R$.

Fix $\epsilon=1/500$. Suppose that all six indices are at least
$r^{1-\epsilon}$. We project $W_d$ in the first four coordinates
only, and $W_p$ in the remaining two only. The projections are on
opposite sides of the matrix product and need not match. In \eqref{four}
we have $\prod_{i\le4}(R_i/d)\ge d^{-1/18}$ for sufficiently large
$X$, since $d=r^{1+o(1)}$. Hence \eqref{four} and Lemma~\ref{easy}
give respectively the two bounds
\[
 \ll d^{1/2}\sqrt{R_1R_2R_3R_4},\qquad
 \ll p^{3/2}\sqrt{R_5R_6}.
\]
Each singular index now occurs exactly once under a square root.
Multiplying by the six bounds from the first term of
\eqref{block}, the rank factors cancel. The contraction of the
blocks is therefore bounded by
\begin{equation}\label{high}
 \ll L^{6}d^{1/2}p^{3/2}
 =L^6 pd\sqrt{p/d}
 \ll L^6 X/K_* .
\end{equation}
This is where the asymmetry of the two primes gives the saving.
In particular, the four-coordinate projection theorem is needed only
over the larger prime and for a single choice of four coordinates.

\subsection{Small ranks}
The following comparison keeps the sparse Fourier expansion intact
whenever the first bound below is used. Let $k$ be the number of sparse
slots. First choose singular blocks \emph{only for the residual slots}.
Write
\[
 s_i=r^{1-e_i}\ \text{in sparse slots},\qquad
 R_i=r^{1-a_i}\ \text{in residual slots},\qquad
 E=\sum_{\rm sparse}e_i,\quad A_0=\sum_{\rm residual}a_i .
\]
All exponents are nonnegative for large $X$. In estimates aimed at a
fixed power saving in $r$ we absorb powers of $L$, including fixed
powers of $K_*$, into $r^{o(1)}$.

\paragraph{First bound.}
For $k\le5$ expand each sparse slot into normalised characters on both
fields. The sum of absolute coefficients costs
$r^{k/2-E/2+o(1)}$. For each term, the two fixed-frequency tensor
norms multiply to $O((pd)^{(5-k)/2})$ by Lemma~\ref{easy}.
The residual operators cost at most $r^{-(6-k)/2+A_0/4+o(1)}$ by
\eqref{block}. Thus the contraction is at most
\begin{equation}\label{first}
 r^{2+A_0/4-E/2+o(1)}.
\end{equation}
For $k=2$ we improve this to $r^{2-E/2+o(1)}$. Indeed project at the
residual slot with largest $a_i$ on both sides. The one-versus-three
operator bound in Lemma~\ref{easy} replaces the product of norms by
$O(pd\, R_i)$, gaining $r^{-a_i+o(1)}$ with $a_i\ge A_0/4$.

For $k=6$ we have a bound $r^{2-E/3+o(1)}$. If $N\ne0$, Lemma~\ref{easy} gives
$r^{2-E/2+o(1)}$ directly on the retained pairs. If $N=0$, expand the product
of the two bounds in part 3 of that lemma. Terms with a constant
factor $1/p$ or $1/d$ give at most $r^{2-E/2+o(1)}$. For the two
simultaneous cone conditions fix the offsets in the sparse expansions.
Keeping the slot of largest $s_i$ until last, each of the two equations
determines at most two field frequencies in that slot because the
inverse diagonal coefficients are nonzero. This leaves at most four
joint frequencies, hence at most four original indices. For each fixed
offset the last coefficient then costs $O(L^{O(1)}/\sqrt{\max_i s_i})$
times the summable offset weight. The other five slots use their
absolute coefficient sums. Summing the offsets gives
\[
 \ll L^{O(1)}\frac{\prod_i\sqrt{s_i}}{\max_i s_i}
 \le L^{O(1)} r^{2-E/3}.
\]

\paragraph{Second bound.}
Now also split the sparse slots by singular indices $R_i=r^{1-b_i}$.
Write $B_0=\sum_{\rm sparse} b_i$, let $m_1,m_2$ be the two largest
among all six deficits $a_i,b_i$, and put
$D_0=\sum_{\rm sparse}(e_i-b_i)_+$, with $x_+=\max(x,0)$.
By \eqref{block} the product of the six operator norms is at most
\[
 r^{-3+(A_0+B_0+E-D_0)/4+o(1)} .
\]
Indeed in a sparse slot the excess exponent over $-1/2$ is at most
$\min(b_i/2,(b_i+e_i)/4)$. Project at the two slots giving $m_1,m_2$.
Lemma~\ref{easy} gives a product of projected norms at most
$r^{5-m_1-m_2+o(1)}$. Thus the contraction of the blocks is bounded by
$r^{2+H+o(1)}$ with
\begin{equation}\label{second}
 H=\frac{A_0+B_0+E-D_0}{4}-m_1-m_2
 \le \frac{E}{6}-\frac{A_0}{12}.
\end{equation}
Here $m_1+m_2\ge(A_0+B_0)/3$ and $D_0\ge(E-B_0)_+$.
Equality in the last bound requires $B_0=E$, all six rank deficits
equal and $b_i=e_i$ in every sparse slot.

\paragraph{Combining the bounds.}
For $A_0+E\ge\epsilon/100$ there is a fixed power saving from either
the first bound or the second bound for \emph{all} choices of the
sparse singular blocks. Indeed, for $k\le5$, $k\ne2$, if the first
excess exponent is nonnegative then $A_0\ge2E$. The second is strictly
negative unless $A_0=2E$ with equality in \eqref{second}. Equality
with $A_0+E>0$ forces $(6-k)=2k$, so $k=2$. In that case the improved
first bound is strict when $E>0$, and the second is strict when
$E=0$. For $k=6$ use its first bound. Uniform strictness follows by
compactness, taking the maximum of $H$ over the entire cube of
sparse deficits in $[0,1]^k$ before comparing it with the first
excess exponent. Thus we never apply the Fourier bound to a singular
block of a sparse piece.

If $A_0+E<\epsilon/100$, split all sparse slots. When a deficit is
at least $\epsilon$, the intermediate bound
$H\le E/4-(A_0+B_0)/12$ gives a fixed power saving. All remaining
blocks are covered by \eqref{high}. The number of pieces and of
singular blocks in each coordinate is $O(L)$ at each step. All fixed
power savings absorb any fixed logarithmic losses, and only
\eqref{high} contributes a logarithmic loss to \eqref{goal}. In fact it
costs $L^6$ per term and there are $O(L^{12})$ choices of pieces and
blocks, so $C_J=20$ suffices for sufficiently large $X$ depending on
$J,\lambda$. This proves Proposition~\ref{CRT}.

\begin{proof}[Conclusion of Theorem~\ref{replace}]
In \eqref{reduce} fix $J>2(A+t+10)$ and use Proposition~\ref{CRT}.
Now choose $\lambda>A+4b+C_J+2$. Both error terms in addition to
$L^{-A}$ are $O(L^{-A})$. All estimates used to choose $C_J$ were
independent of this last choice, or had a fixed power saving in $X$.
\end{proof}

\section{Application to the primes}\label{primes}
We first replace the prime weights by a single comparison weight.
We then count solutions subject to the congruence conditions arising
in its expansion. We require $M$ nonsingular, the block between the first three and last
three coordinates invertible, and all principal blocks of size five
nonsingular. Each is a nonempty open condition.

\subsection{One comparison weight}
Put
\[
 w=\exp((\log L)^2),\qquad
 C_w(n)=\prod_{\ell\le w,\ \ell\ {\rm prime}}
                      (1-1/\ell)^{-1}\ind_{\ell\nmid n}.
\]
Mertens' theorem gives $0\le C_w\ll(\log L)^2$. We claim that
$\vp-C_w$ satisfies \eqref{maj}. For $q\le L^K$ and $b\bmod q$,
Siegel--Walfisz gives, for every fixed $H$ and uniformly for $0\le t\le X$,
\[
 \sum_{\substack{n\le t\\n\equiv b(q)}}\vp(n)
 =\ind_{(b,q)=1}\frac{t}{\varphi(q)}+O_{K,H}(XL^{-H}).
\]
For $t<\sqrt X$ the error follows trivially. Nonreduced classes
contribute at most the prime divisors of $q$.

The same assertion holds for $C_w$. In a reduced class, sieve out
only primes not dividing $q$. If $d$ is a product of these primes, the
Chinese remainder theorem gives $t/(qd)+O(1)$ integers in the class
divisible by $d$. Truncate inclusion-exclusion just before order
$j=\lceil(\log L)^2\rceil$. At a point lying in $k$ of the excluded
events the absolute error is at most $\binom{k}{j}$, by the alternating
binomial identity. Thus the intersections of order $j$ majorise the
error. The number of terms, including this majorant, is at most
$(j+1)w^j=X^{o(1)}$. Apart from the normalising factor, the tail
in the densities is bounded by
\[
 \sum_{h\ge j}\frac{(\sum_{\ell\le w}1/\ell)^h}{h!}\ll_H L^{-H}
\]
where the inner sum is over primes. All prime divisors of $q$ are
eventually $\le w$, so nonreduced classes vanish. In a reduced class
the completed main term is
\[
 \frac{t}{q}\prod_{\ell\le w}(1-1/\ell)^{-1}
                  \prod_{\substack{\ell\le w\\\ell\nmid q}}(1-1/\ell)
 =\frac{t}{\varphi(q)},
\]
where both products are over primes. Partial summation for the twist
$e(-\tau n/X)$ costs $O(1+|\tau|)$, and summation over classes costs at
most $q$. Taking the exponent in the progression estimates larger than
$H+2K+1$ proves \eqref{maj}. Telescoping the six slots and applying
Theorem~\ref{replace} at the position of the difference gives
\begin{equation}\label{primecompare}
 X^{-4}\sum_{\substack{z\in[X]^6\\ Q(z)=N}}
 \left(\prod_i\vp(z_i)-\prod_i C_w(z_i)\right)\ll_A L^{-A}.
\end{equation}

\subsection{Quadratic sums and coordinate slices}
We now estimate the sum weighted by $\prod_i C_w(z_i)$ in
\eqref{primecompare}. In this section smooth functions have support
in fixed compact boxes. Write $\|\psi\|_{C^8}$ for the maximum of the
supremum norms of the derivatives of orders zero through eight.

\begin{lemma}\label{smoothsums}
Let $F$ be a fixed nonsingular integral quadratic form in $s=5$ or $6$
variables. For $\alpha=a/q+\beta/X^2$ with $(a,q)=1$, $q\le X$ and
$|\beta|\le X/q$, uniformly in $\xi\in\R^s$, one has
\begin{equation}\label{smoothbound}
 \left|\sum_{z\in\Z^s}\psi(z/X)e(\alpha F(z)+\xi\cdot z)\right|
 \ll_F \|\psi\|_{C^8}X^s\{q(1+|\beta|)\}^{-s/2}.
\end{equation}
For the form $Q$ of Theorem~\ref{main}, uniformly in $n,N\in\Z$ and $i$,
\begin{equation}\label{slice}
 \#\{z\in[X]^6:Q(z)=N,\ z_i=n\}\ll_Q X^3 .
\end{equation}
\end{lemma}
\begin{proof}
First take a nonzero integer $k$ and a fixed smooth function $\rho$
of one variable. Put
\[
 G_q(a,j)=\sum_{b\bmod q} e_q(akb^2+jb),\qquad
 I(\beta,\lambda)=\int_\R \rho(v)e(k\beta v^2+\lambda v)\,dv.
\]
Poisson summation on each residue class gives
\[
 \sum_{n\in\Z}\rho(n/X)e(k\alpha n^2+\xi n)
 =\frac Xq\sum_{j\in\Z}G_q(a,j) I\big(\beta,X(\xi-j/q)\big).
\]
Squaring the complete sum and grouping pairs by their difference $h$
leaves only $2akh=0\bmod q$, so $|G_q(a,j)|^2\le q(2k,q)$.
The integral is $O_{k,\rho}((1+|\beta|)^{-1/2})$. For $|\beta|>1$,
one can remove the interval on which $|2k\beta v+\lambda|\le
|\beta|^{1/2}$ and integrate by parts once on either side. When
$|\lambda|>C_{k,\rho}(1+|\beta|)$, two integrations by parts give
$O_{k,\rho}(|\lambda|^{-2})$. The arguments $X(\xi-j/q)$ are spaced
by $X/q\ge\max(1,|\beta|)$. Only $O_{k,\rho}(1)$ of them are in the
central range, and summing the tail gives
\begin{equation}\label{onedim}
 \left|\sum_n\rho(n/X)e(k\alpha n^2+\xi n)\right|
 \ll_{k,\rho} X\{q(1+|\beta|)\}^{-1/2}.
\end{equation}

Choose a rational orthogonal basis for $F$ and clear denominators in
its vectors. The resulting integral matrix $U$ has nonzero determinant
and $F(Uv)=\sum_i k_i v_i^2$ with $k_i\in\Z\setminus\{0\}$. Sum on the
finitely many cosets $z=b+Uu$ of $U\Z^s$. The translation changes only
the constant and linear terms of the phase. In $u/X$ insert fixed
one-variable smooth cutoffs whose product equals one on the support
of $\psi(b/X+Uu/X)$. Separate the latter function by Fourier inversion.
The $L^1$ norm of its Fourier transform is $O_F(\|\psi\|_{C^8})$ by
integration by parts, since $s<8$. Multiplying \eqref{onedim} in the
$s$ variables proves \eqref{smoothbound}. The same argument with
integrals in place of sums gives
\begin{equation}\label{realdecay}
 \left|\int_{\R^s}\psi(v)e(\beta F(v))\,dv\right|
 \ll_F\|\psi\|_{C^8}(1+|\beta|)^{-s/2}.
\end{equation}

With $z_i=n$ fixed, the quadratic part in the other variables is the
corresponding nonsingular principal five-variable form. The terms
depending on $n$ are constant or linear in those variables.
Majorise their box by a fixed nonnegative smooth cutoff in the scaled
variables. Apply orthogonality in $\alpha$ and then \eqref{smoothbound}
with $s=5$. The Dirichlet arcs cover the circle. There are at most $q$
numerators at denominator $q$ and $d\alpha=X^{-2}\,d\beta$, so the
resulting bound is
\[
 \ll_Q X^3\sum_{q\ge1}q^{-3/2}
          \int_\R(1+|\beta|)^{-5/2}\,d\beta\ll_Q X^3.
\]
This proves \eqref{slice}.
\end{proof}

\subsection{The smooth count with congruence conditions}
For a prime $\ell$ let $B_\ell$ be a function on $\Z_\ell^6$ of
absolute value at most one, depending only on residues modulo
$\ell^{k_\ell}$. Take $B_\ell=1$ and $k_\ell=0$ off a finite set.
Put $m=\prod_\ell\ell^{k_\ell}$, $B(z)=\prod_\ell B_\ell(z)$ and
\[
 [B_\ell]_\ell=\lim_{j\to\infty}\ell^{-5j}
   \sum_{\substack{z\bmod\ell^j\\Q(z)\equiv N\bmod\ell^j}} B_\ell(z).
\]
The summation is over vectors of six residues. For a smooth $\psi$ put
\[
 J_\psi(\beta)=\int_{\R^6}\psi(v)e(\beta Q(v))\,dv,\qquad
 \cI_\psi(s)=\int_\R J_\psi(\beta)e(-\beta s)\,d\beta .
\]

\begin{lemma}\label{localcount}
The limits defining $[B_\ell]_\ell$ exist. Uniformly for
$m\le X^{1/240}$, all $N$ and all such local functions, we have
\begin{equation}\label{sm}
 X^{-4}\sum_{\substack{z\in\Z^6\\Q(z)=N}}\psi(z/X)B(z)
 =\cI_\psi(N/X^2)\prod_\ell [B_\ell]_\ell
   +O_Q\big(\|\psi\|_{C^8} X^{-1/40}\big)
\end{equation}
for all sufficiently large $X$.
\end{lemma}
\begin{proof}
Write $Y=X^{1/20}$. Retain the arcs
$\alpha=a/q+\beta/X^2$ with $q\le Y$, $(a,q)=1$ and $|\beta|\le Y$.
They are disjoint for large $X$, since distinct centres are spaced
by at least $Y^{-2}$. Expand $B$ in characters modulo $m$.
There are at most $m^6$ terms and every coefficient has modulus at most
one. By \eqref{smoothbound} the contribution of the complement to the
normalised count, after inserting the circle integral, is
\[
 \ll_Q \|\psi\|_{C^8} m^6
 \sum_{q\ge1} q^{-2}\!
 \int_{\{\beta:\ q>Y\ \text{or}\ |\beta|>Y\}}
                 (1+|\beta|)^{-3}\,d\beta
 \ll_Q \|\psi\|_{C^8}m^6/Y.
\]

On a retained arc set $H=\operatorname{lcm}(m,q)$ and
\[
 A_q(a)=H^{-6}\sum_{z\bmod H}B(z)e_q(aQ(z)),\qquad
 C(q)=\sum_{a\bmod q}^{*} e_q(-aN)A_q(a).
\]
On each coset modulo $H$, approximate the sum of
$\psi(z/X)e(\beta Q(z/X))$ by its integral on a grid of mesh $H/X$.
The derivative on the fixed support is $O_Q(\|\psi\|_{C^8}(1+|\beta|))$.
It follows that
\[
 X^{-6}\sum_z B(z)\psi(z/X)e(\alpha Q(z))
 =A_q(a)J_\psi(\beta)
   +O_Q\left(\|\psi\|_{C^8}\frac{H(1+|\beta|)}{X}\right).
\]
Since $H\le mq$, summing this error over the numerators and integrating
in $\beta$ gives $O_Q(\|\psi\|_{C^8}mY^5/X)$ for the normalised count.
The main term so far is
\[
 \sum_{q\le Y} C(q)\int_{-Y}^Y J_\psi(\beta)e(-\beta N/X^2)\,d\beta .
\]

For $(a,q)=1$ and any $c\in\Z^6$ we have
\begin{equation}\label{complete}
 \left|q^{-6}\sum_{z\bmod q}e_q(aQ(z)+c\cdot z)\right|^2
 \le q^{-6}\#\{h\bmod q:2Mh=0\bmod q\}\ll_Q q^{-6}.
\end{equation}
Indeed, on differencing, orthogonality forces the displayed condition,
and the adjugate of $2M$ bounds the kernel by $(q,\det(2M))^6$.
This argument includes even moduli. In the expansion of $B$ into
characters modulo $m$, averaging on lifts from modulus $q$ annihilates
every character that does not descend to modulus $q$. Applying
\eqref{complete} to the rest gives $|C(q)|\ll_Q m^6 q^{-2}$.
Together with \eqref{realdecay}, this extends both the sum and the
integral at cost $O_Q(\|\psi\|_{C^8}m^6/Y)$. For $m\le X^{1/240}$ we have
$mY^5/X\le m^6/Y\le X^{-1/40}$, as required in \eqref{sm}.

It remains to identify the series. For $h\ge0$ define
\[
 c_\ell(h)=
 \sum_{a\bmod\ell^h}^{*}
 \E_{z\bmod\ell^{\max(h,k_\ell)}} B_\ell(z)
                    e_{\ell^h}\big(a(Q(z)-N)\big).
\]
For $h=0$ the character is trivial and $c_\ell(0)$ is the mean of
$B_\ell$. By the Chinese remainder theorem the characters of exact
denominator $q$ correspond to independent local characters of exact
denominators $\ell^{v_\ell(q)}$. Hence
\[
 C(q)=\prod_\ell c_\ell(v_\ell(q)),\qquad
 \sum_{q\ge1}C(q)=\prod_\ell\sum_{h\ge0}c_\ell(h).
\]
This expansion is absolutely convergent. At $\ell\nmid m$ the terms
with $h\ge1$ are $O_Q(\ell^{-2h})$ by \eqref{complete}, and at the
finitely many remaining primes the same bound holds with an additional
factor $\ell^{6k_\ell}$. We have kept the exponent-zero factors, so
the formula is valid even when one of the means vanishes.
For $j\ge k_\ell$, summing over characters of all orders dividing
$\ell^j$ gives
\[
 \sum_{h=0}^j c_\ell(h)
 =\ell^j\E_{z\bmod\ell^j} B_\ell(z)\ind_{Q(z)\equiv N\bmod\ell^j}.
\]
This proves existence of the local limits and identifies their product
with the series, completing the proof.
\end{proof}

\subsection{Local densities and the sieve}
For each prime $\ell$ write
\[
 U_\ell(z)=\ind_{\ell\nmid z_1\cdots z_6},\quad
 E_\ell(z)=1-U_\ell(z),\quad s_\ell=[1]_\ell,\quad
 t_\ell=[E_\ell]_\ell .
\]
In particular $b_\ell(N)=(1-1/\ell)^{-6}(s_\ell-t_\ell)$.
We claim, uniformly in $N$, that
\begin{equation}\label{localbounds}
 s_\ell=1+O_Q(\ell^{-2}),\qquad
 b_\ell(N)=1+O_Q(\ell^{-2}),\qquad 0\le t_\ell\ll_Q \ell^{-1}.
\end{equation}
The sum of the absolute Fourier coefficients of $U_\ell$ with
probability normalisation is at most $2^6$. In fact the one-variable
factor is $1-\ell^{-1}\sum_{a\bmod\ell} e_\ell(az_i)$. Thus for
$1,U_\ell,E_\ell$ the terms $h\ge1$ of the local series just proved
contribute in total $O_Q(\sum_{h\ge1}\ell^{-2h})$ by \eqref{complete}.
Their terms of exponent zero are respectively $1$, $(1-1/\ell)^6$ and
$1-(1-1/\ell)^6$. This proves \eqref{localbounds}.

For fixed $\ell$ a solution in $(\Z_\ell^\times)^6$ gives a lower
bound for $b_\ell(N)$ depending only on $Q,\ell$. To see this, let
$v=v_\ell(\det(2M))$. At the given solution some component of the
gradient $2Mz$ has valuation at most $v$, by the adjugate identity and
the fact that the coordinates are units. Vary the other five coordinates
arbitrarily in their classes modulo $\ell^{2v+1}$. At the original
value of the selected coordinate the resulting polynomial $Q-N$ is
zero modulo $\ell^{2v+1}$ and the derivative has valuation at most $v$.
Hensel's lemma therefore gives a unit root. For $j\ge2v+1$ we obtain
at least $\ell^{5(j-2v-1)}$ solutions in units modulo $\ell^j$.
Combining this at finitely many primes with \eqref{localbounds} at
all large primes gives $\cS_Q(N)\asymp_Q1$ under the local hypotheses.
The upper bound holds for all $N$.

It remains to evaluate the comparison count. Put
$Z_w=\prod_{\ell\le w}(1-1/\ell)^{-6}$, with products over primes.
For squarefree $d$ supported on these primes define
$E_d^{\,*}(z)=\prod_{\ell\mid d}E_\ell(z)$, including $E_1^{\,*}=1$,
and let $\omega(d)$ count its prime factors. Then
\[
 \prod_i C_w(z_i)=Z_w\prod_{\ell\le w}(1-E_\ell(z)).
\]
We truncate this product before order $j=\lceil(\log L)^2\rceil$,
as in the one-variable argument. The absolute error after division by
$Z_w$ is at most $\sum_{\omega(d)=j}E_d^{\,*}(z)$, where $d$ is restricted
as above. For each term up to and including order $j$ the period is
at most $w^j=X^{o(1)}$, and there are $X^{o(1)}$ terms. For a nonnegative
smooth cutoff $\psi$ we may thus apply Lemma~\ref{localcount} both to
the truncated sum and to its error majorant. Each $E_d^{\,*}$ gives
the local product
\[
 \prod_{\ell\mid d} t_\ell\prod_{\ell\nmid d}s_\ell .
\]
The second product is bounded uniformly in $d,N$ by \eqref{localbounds}.
By the bound on $t_\ell$, the total contribution at order $h$ in the
local expansion, before normalisation and without the real integral,
is bounded by
\[
 \ll_Q \frac1{h!}\left(C_Q\sum_{\ell\le w,\ \ell\ {\rm prime}}
                                  \frac1\ell\right)^h .
\]
For any fixed $A$ the sum of this bound over $h\ge j$ is
$O_{Q,A}(L^{-A})$ by the factorial in the denominator. This bounds
both the majorant and the cost of extending the local main terms.
It absorbs $Z_w\ll(\log w)^6$ and any fixed power of $L$ upon increasing
$A$. The total error from \eqref{sm} is
$O_Q(\|\psi\|_{C^8}X^{-1/40+o(1)})$.

The completed product, including $Z_w$, is
$\prod_{\ell\le w}b_\ell(N)\prod_{\ell>w}s_\ell$. Replacing $s_\ell$
by $b_\ell(N)$ for $\ell>w$ changes it by $O_Q(w^{-1})$ by telescoping
and \eqref{localbounds}. Consequently, for nonnegative cutoffs of
fixed compact support with $\|\psi\|_{C^8}\ll L^B$ for any fixed $B$,
\begin{equation}\label{roughcount}
 X^{-4}\sum_{\substack{z\in\Z^6\\Q(z)=N}}\psi(z/X)\prod_i C_w(z_i)
 =\cS_Q(N)\cI_\psi(N/X^2)+O_{Q,A,B}(L^{-A}).
\end{equation}
Here we have used \eqref{realdecay} to bound $|\cI_\psi|$ by
$O_Q(\|\psi\|_{C^8})$.

\subsection{The sharp box and removal of logarithms}
For bounded product weights $\prod_i h_i(v_i)$ supported in a fixed box,
the absolute value of their integral against $e(uQ(v))$ is
$\ll_Q(1+|u|)^{-3/2}\prod_i\|h_i\|_2$. For $|u|\ge1$ absorb the
two internal quadratic phases into the two triples, use Cauchy and
Plancherel, and change variables by $u$ times the invertible cross
block. For smaller $u$ use the support bound. This gives absolute
convergence of the outer integral defining $\cI_Q$, continuity in
$s$, and uniform convergence of the real densities of smooth inner
and outer product approximations of the box. The last assertion follows
by telescoping and convergence of the factors in $L^2$. More precisely,
use inner and outer smooth approximations to $\ind_{(0,1]}$ bounded by
one, differing only in boundary strips of width $L^{-2A-4}$ and with
derivatives of order $k$ bounded by $O_k(L^{(2A+4)k})$. Their product
densities differ by $O_Q(L^{-A-2})$. Applying \eqref{roughcount} to both cutoffs
bounds the sharp comparison sum from above and below. Combining these
bounds with \eqref{primecompare} proves \eqref{weighted}. Fourier inversion
identifies $\cI_Q$ with the continuous density of the image of Lebesgue
measure on the box under $Q$. At a preimage in $(0,1)^6$ the gradient
is nonzero, so the density is positive by a local change of variables.
It has a positive minimum on the indicated compact set.

By the five-variable estimate \eqref{slice}, summing over the
coordinate and its possible values, the solutions with at least one
coordinate at most $X/L^{10}$ number $O_Q(X^4/L^{10})$. Their total
logarithmic weight is $O_Q(X^4/L^4)$.
For all other prime solutions $\log z_i=L+O(\log L)$ in every slot.
This proves the last assertion of Theorem~\ref{main}.

\appendix
\section{Certificate for the nonempty open set}\label{cert}
Here are reproducible details for \eqref{word}. The finite calculation
certifies just the nonvanishing of a rational function of $M$. For a
fixed rational $M$ satisfying that condition it remains nonzero modulo
all sufficiently large primes.

Take the witness
\[
 M=\begin{pmatrix}
 -2&3&-4&0&-4&2\\
 3&2&2&-2&-4&-1\\
 -4&2&2&4&0&3\\
 0&-2&4&-4&-2&-3\\
 -4&-4&0&-2&2&0\\
 2&-1&3&-3&0&2
 \end{pmatrix}.
\]
Let $A$ and $C$ be the leading $4\times 4$ principal submatrices
of $M$ and $M^{-1}$,
respectively. Define $T(\alpha,\beta,\gamma)$ by simultaneously
permuting rows and columns of
$\left(\begin{smallmatrix}2\alpha A&\gamma I_4\\
\gamma I_4&2\beta C\end{smallmatrix}\right)$
into order $(1,2,5,6,3,4,7,8)$. The Hessian in \eqref{symmap} is
$T(a/4-b^2/a,-1/(4a),-b/a)$. Its two derivatives at $(1,j)$ are
\[
 T(1/4+j^2,1/4,j),\qquad T(-2j,0,-1).
\]
All of the following arithmetic can be done modulo 1009.
Start with $W=I_8$ and an empty list of derivative matrices. For
$j=0,\ldots,17$ compute $G$ by \eqref{symmap} at $(1,j)$.
For each of the two derivative Hessians use the same block names
with a dot, and compute
\[
 \dot X_0=-H^{-t}\big(\dot H^t X_0+[\dot R_0\ 0]\big),\qquad
 \dot G=\begin{pmatrix}\dot X_0\\
       \dot L_0 X_0+ L_0 \dot X_0+[\dot H\ 0]\end{pmatrix}.
\]
For odd $j$ replace $G$ by its inverse and the two derivatives by
$-G\dot G G$ using the new $G$. Right multiply all previous derivative
matrices by $G$ and append $W\dot G$ for each new derivative in the order
$a,b$. Then put $W\gets WG$.

At the end right multiply each of the 36 derivatives by $W^{-1}$.
Read from each resulting matrix its top left $4$ by $4$ block,
the upper triangle of the top right block and the upper triangle of
the bottom left block, in that order, each in row-major order including
the diagonal. Form a matrix with these vectors as columns. Its
determinant is $382\pmod {1009}$. (Python code available on request.)

The selected entries are
linear coordinates on the symplectic Lie algebra. This gives rank 36
as required. Since the affine space of symmetric matrices
is irreducible, the finite intersection of this and all the other
nonempty open conditions in the proof is nonempty. The integral points
are Zariski dense.

For a witness satisfying all the conditions simultaneously, take the
positive definite matrix
\[
 M_0=\begin{pmatrix}
 56&-8&-5&2&-2&10\\
 -8&57&-4&3&4&-11\\
 -5&-4&61&10&-9&-3\\
 2&3&10&63&10&10\\
 -2&4&-9&10&61&-8\\
 10&-11&-3&10&-8&56
 \end{pmatrix}.
\]
Strict diagonal dominance gives positive definiteness. The same
calculation gives determinant $374\bmod 1009$ for the Jacobian in the
displayed coordinate order. For completeness, the following is a list
of the other checks, all performed modulo 1009. Write $M=M_0$,
$D=M^{-1}$, and use subscripts for row and column sets.
\begin{enumerate}
\item The principal minors of $M$ of order five, the diagonal entries
of $D$, and $\det M_{T,T^c}$ for $|T|=3$ are all nonzero.
\item For each two-element set $S$, put $R=S^c$, $B=M_{S,R}$ and
$C=M_{R,R}$. The matrices $C$, $BC^{-1}B^t$ and $D_{R,R}$ are
invertible. For each $i\in R$ and $T=R\setminus\{i\}$, the block
$D_{T,T}$ is invertible and $D_{\{i\},T}$ is nonzero.
\item For each such $S$ and each two-element subset $I$ of $R$,
the three matrices
\[
 M_{S,I},\qquad D_{S,I},\qquad
 \begin{pmatrix}M_{S,R}\\M_{I,R}\end{pmatrix}
\]
are invertible. With $S=\{5,6\}$, the last matrix gives injectivity of
$h\mapsto(Mh)_I$ on the plane in Section~\ref{proj}, and the first
matrix with $I$ replaced by $R\setminus I$ gives injectivity of
$h\mapsto h_I$.
\end{enumerate}
These modular checks certify nonvanishing over $\Q$.

\end{document}